\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=2.8cm]{geometry}
\usepackage{amssymb,amsmath,mathtools,graphicx,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Q}{\mathbb Q}
\newcommand{\gen}{\gamma}
\newcommand{\G}{\mathcal G}

\title[Genus of pairwise intersecting graph arrangements]{A sharp genus bound for pairwise intersecting graph arrangements}
\author{Vamshi Jandhyala}
\address{London, United Kingdom}
\date{Version 3, 27 December 2026 (version 2: 21 December 2026; version 1: 15 December 2026)}
\hypersetup{pdftitle={A sharp genus bound for pairwise intersecting graph arrangements},pdfauthor={Vamshi Jandhyala}}

\begin{document}
\begin{abstract}
Let a graph with a fixed rotation system be covered by pairwise intersecting connected subgraphs. If the graph has orientable genus at least $h\ge1$ with these rotations, the union of at most $4h$ members already has genus at least $h$. We prove this by localizing alternating forms on the cycle space. The optimal support bound for a $k$-form, $k\ge2$, is $2k$ in characteristic different from two and $2k+1$ in characteristic two. The genus bound is attained even for arrangements of simple arcs in which each pair crosses exactly once. In particular, the realizability of prescribed signed thrackle data on the sphere is determined by restrictions to four edges.
\end{abstract}
\maketitle

\section{The size of a genus witness}
A rotation system assigns a cyclic order to the incident half-edges at each vertex of a finite graph $G$. Every subgraph inherits its rotations by deletion. Write $\gen(G)$ for the minimum genus of a closed connected orientable surface admitting an embedding that respects these rotations. We always keep the rotation system fixed.

Let $\G=(G_i)_{i\in I}$ be a finite family of nonempty connected subgraphs with union $G$. Suppose that $G_i$ and $G_j$ have a common vertex whenever $i\ne j$. Multiple common vertices, shared edges and vertices belonging to several members are allowed. Write $G[J]=\bigcup_{i\in J}G_i$.

\begin{theorem}\label{thm:main}
For every integer $h\ge1$, if $\gen(G)\ge h$, some $J\subseteq I$ with $|J|\le4h$ satisfies $\gen(G[J])\ge h$. For each $h$ the bound is sharp even when all members are paths, each two have exactly one vertex in common, their four half-edges alternate there, and no three members meet.
\end{theorem}

Equivalently, embeddability in genus $g$ is determined by subfamilies of size at most $4g+4$. All subfamilies are tested. No distinguished member has to be present in the witness.

Ortner~\cite{O} established the four-member criterion on the sphere for arrangements of pseudocircles, where each pair crosses twice. Colin de Verdière, Medina, Roldán-Pensado and Salazar~\cite{C} proved the sharp $4g+4$ bound for pseudocircles in arbitrary orientable genus. Ortner had asked whether subarrangements of size $4+g$ suffice in genus $g$, and the first arXiv version of~\cite{C} (\href{https://arxiv.org/abs/1704.07688v1}{arXiv:1704.07688v1}) recorded this as open. The tightness of $4g+4$ answers it in the negative for every $g\ge1$. For connected subgraphs with one distinguished member meeting every other member they proved the sharp bound $4g+5$, with the distinguished member included. Their proof for pseudocircles starts the induction with Ortner's theorem. We prove the four-member base case for arbitrary pairwise intersecting connected members and give a uniform argument for every genus. The examples here also show sharpness with only one intersection per pair.

For the application to thrackles a member is one subdivided edge. Two members meet at a graph vertex or a prescribed crossing. At genus zero a failed prescription can therefore be witnessed on just four edges, even if those edges are far apart in the original graph.

The proof separates two roles of the hypotheses. A single member meeting all the others gives short generators of the cycle space. Pairwise intersection lets us change the distinguished member inside a multilinear expansion. An alternating form then eliminates the one excess label.

\section{Localizing an alternating form}
Write $Z(H)$ for the cycle space of a graph $H$ over a field $\mathbb K$, regarded as a subspace of $Z(G)$ by extension by zero. A cycle here may be any circulation over $\mathbb K$. We say it is supported on a set of labels $J$ if it belongs to $Z(G[J])$.

\begin{lemma}\label{lem:gens}
Choose a label $r$. There exist alternating triangular cycles $T(i,j,k)$ supported on their three labels such that $Z(G)$ is spanned by cycles supported on one or two labels together with the cycles $T(r,i,j)$. Moreover
\[
 T(i,j,k)=T(r,i,j)+T(r,j,k)+T(r,k,i).
 \tag{1}
\]
\end{lemma}

\begin{proof}
Fix a base vertex $b_i$ in each $G_i$. For each pair choose one common vertex and a walk from $b_i$ to $b_j$ through that vertex, first in $G_i$ and then in $G_j$. Denote its oriented chain by $P_{ij}$ and take $P_{ji}=-P_{ij}$ and $P_{ii}=0$. Put $T(i,j,k)=P_{ij}+P_{jk}+P_{ki}$. Equation (1) follows by cancellation.

Closed walks span the cycle space, for example by the fundamental cycles of a spanning tree. Assign each edge occurrence of such a walk to a member containing it. A walk using one label is already covered. Otherwise, at each change from label $i$ to label $j$ through a vertex $v$, form a chain $Q_{ij,v}$ from $b_i$ to $v$ in $G_i$ and then from $v$ to $b_j$ in $G_j$. Subtract the sum of these chains from the original walk. Each run with a fixed label, together with its two compensating paths to the base vertex, gives a cycle in that member. Each $Q_{ij,v}-P_{ij}$ is supported on two labels. Finally the sum of the $P_{ij}$ along the cyclic label sequence is the sum of the corresponding $T(r,i,j)$, by telescoping.
\end{proof}

\begin{lemma}\label{lem:form}
Let $k\ge2$ and $\operatorname{char}\mathbb K\ne 2$. If an alternating $k$-linear form $F$ on $Z(G)$ vanishes on $Z(G[J])^k$ for every $|J|\le2k$, then $F=0$.
\end{lemma}

\begin{proof}
Suppose otherwise. Choose an inclusion-minimal subfamily on whose cycle space $F$ is nonzero, and work within it. Its size exceeds $2k$. Expand by Lemma~\ref{lem:gens} with one fixed root $r$. A nonzero tuple of generators uses at most $2k+1$ labels, since each argument uses at most two labels besides $r$. By minimality there are exactly $2k+1$ labels. In every nonzero tuple the two nonroot labels per argument are distinct and disjoint across arguments. At least one argument is a rooted triangle, since otherwise the root could be omitted.

If one argument is supported on just two nonroot labels, choose one of them, $a$, as a new root. Replace every triangle $T(r,i,j)$ in the tuple by $T(a,i,j)$. This preserves the value. Indeed, by (1) the difference consists of two terms each missing one of $i,j$, which occurs nowhere else. This remains true as the replacements proceed, because the only label being introduced is $a$. The resulting tuple omits $r$, a contradiction.

We are left with $k$ rooted triangles. Keep the last $k-2$ arguments fixed, writing their list as $U$. For the remaining four nonroot labels write $E_{ij}=T(r,i,j)$ and
\[
 X(ab,cd)=F(E_{ab},E_{cd},U).
\]
This changes sign on reversing either pair or exchanging the pairs.

For every permutation $a,b,c,d$ of these labels, replace each $E_{uv}$ in $U$ by $T(a,u,v)$, obtaining $U_a$. The tuple below omits $r$, so
\[
 0=F\big(T(a,b,c),T(a,b,d),U_a\big).
\]
Expand all arguments by (1). For every entry of $U_a$ only $E_{uv}$ can contribute, since either other term omits $u$ or $v$ altogether. In the first two arguments, the expansions are $E_{ab}+E_{bc}-E_{ac}$ and $E_{ab}+E_{bd}-E_{ad}$. Only two products use all four labels. Hence
\[
 0=-X(bc,ad)-X(ac,bd).
\]
Thus $X$ also changes sign on exchanging the first and third of its four individual labels. Together with the within-pair transpositions this makes it alternating in all four labels. Exchanging the two pairs is an even permutation, yet it negates $X$ by alternation of $F$. Since $2\ne0$ in $\mathbb K$, this forces $X=0$, the final contradiction.
\end{proof}

\section{From cycles to genus}
Take the oriented regular neighbourhood $N$ of $G$ formed from vertex discs and untwisted edge bands according to the rotations. Capping the boundary components gives a closed surface of genus $\gen(G)$. Indeed the capped surface gives an embedding, and any embedding preserving the rotations contains a copy of $N$, so cannot have smaller genus.

The algebraic intersection pairing $\omega$ on $H_1(N;\Q)=Z(G)$ has rank $2\gen(G)$. To see this, capping induces a surjection on first homology, and the pairing is pulled back from the nonsingular intersection pairing of the capped surface. The same argument applies to each nonempty subfamily. Its regular neighbourhood can be taken inside $N$, so its intersection pairing is the restriction of $\omega$. In particular this uses the intrinsic genus of the subfamily even if a face of its embedding in the original surface is not a disc.

If $\gen(G)\ge h$, the exterior power $\omega^{\wedge h}$ is a nonzero alternating $2h$-form. In a symplectic basis modulo the radical it evaluates to $h!$ on $h$ successive symplectic pairs. Conversely this power vanishes on a space where the pairing has rank less than $2h$. Lemma~\ref{lem:form} with $k=2h$ therefore gives a subfamily of at most $4h$ members with genus at least $h$. This proves the upper bound of Theorem~\ref{thm:main}.

The same argument also recovers the upper bound with a distinguished member in~\cite{C}. Take that member as $r$. In the proof of Lemma~\ref{lem:gens} choose $P_{ij}$ only for intersecting pairs, which are the only changes of labels that occur. Each such pair still defines $T(r,i,j)$. Expanding the exterior power on these generators uses at most $4h$ labels besides $r$. The change of root in Lemma~\ref{lem:form} is where we need all pairs to intersect.

\section{Sharpness for arcs crossing once}
Direct four arcs from their initial to their final endpoints. Use the following crossing orders, with a positive sign for $ij$, $i<j$, when the positive cyclic order at the crossing is $i^+,j^+,i^-,j^-$. The superscripts indicate the outgoing and incoming germs.
\begin{center}
\begin{tabular}{c cccc}
\toprule
Arc & 1&2&3&4\\
Order & 234& 143 &124 &213\\
\bottomrule
\end{tabular}\qquad
\begin{tabular}{c cccccc}
\toprule
Pair &12&13&14&23&24&34\\
Sign &$-$&$-$&$-$&$+$&$+$&$-$\\
\bottomrule
\end{tabular}
\end{center}
We use two versions, with initial points free or identified at a vertex $x$ in cyclic order $1234$. Subdivide at the crossings. The following counts can be checked by reversing each directed segment and then taking the preceding germ at its new vertex. The number of orbits is the number $f$ of boundary walks.
\begin{center}
\begin{tabular}{@{}lrrcr@{}}
\toprule
Version & vertices & segments & walk lengths & genus\\
\midrule
Free starts &14&16&14, 18&1\\
Identified starts &11&16&2, 3, 3, 10, 14&1\\
Identified, delete 1 or 2 &7&9&2, 3, 3, 10&0\\
Identified, delete 3 or 4 &7&9&2, 3, 6, 7&0\\
\bottomrule
\end{tabular}
\end{center}
For instance, the two walks of the free version use all $32$ directed segments. The capped surface has Euler characteristic $14-16+2=0$. After a deletion in the identified version the characteristic is $7-9+4=2$.

Delete a small open disc about $x$ in the identified version. We obtain a piece with four ordered ports on one boundary circle. It fits in a torus with a disc removed. After any single deletion the remaining piece fits in a disc with the inherited port order.

\begin{figure}[htbp]\centering
\includegraphics[width=.78\linewidth]{bundles.pdf}
\caption{Three bundles. Each circle marks the boundary where a piece is attached.}\label{fig:bundles}
\end{figure}

As in Figure~\ref{fig:bundles}, on a sphere take $h$ arcs crossing pairwise once, for example sufficiently long segments of lines in general position. Replace each by four parallel tracks. Remove a small disc about one end of each bundle and attach a copy of the piece, labeling its four ports in the required cyclic order for oriented gluing. Each pair of tracks from distinct bundles crosses once in the original sphere, and each pair in one bundle crosses once in its piece. The result lies on a surface of genus $h$.

\par\noindent\begin{minipage}{\linewidth}\setlength{\parindent}{1em}\indent In any realization, trim each bundle to its four-arc piece with free starts. These $h$ disjoint subgraphs have disjoint regular neighbourhoods of genus one. Their symplectic pairs give a block diagonal intersection matrix of rank $2h$, proving the lower bound. After any deletion one piece can be replaced by a disc, reducing the required genus to at most $h-1$. This proves sharpness.\hfill$\square$\end{minipage}

\section{Dependence on the coefficient field}
The use of characteristic different from two in Lemma~\ref{lem:form} is essential. The distinction is about arbitrary alternating forms. For the orientable genus problem we can always use the rational intersection pairing.

\begin{proposition}
Fix $k\ge2$. Among pairwise intersecting connected covers, the least number of members guaranteed to support a nonzero restriction of a nonzero alternating $k$-form on the cycle space is $2k$ if $\operatorname{char}\mathbb K\ne2$, and $2k+1$ otherwise.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:form} gives the first upper bound, and expansion in the generators of Lemma~\ref{lem:gens} gives the second in every characteristic. For a lower bound of $2k$, take $k$ squares with a single common vertex and otherwise disjoint. Split each into two paths from that vertex to its opposite vertex. The resulting $2k$ paths meet pairwise. The cycle space has dimension $k$, and omitting any path lowers this dimension. A nonzero top form therefore requires all $2k$ members.

Now assume characteristic two. Let $n=2k+1$ and take $n$ line segments with one transverse meeting per pair and no triple points. Subdivide them at the crossings to obtain a graph $G$. The cycle space of $G$ is naturally isomorphic to that of the complete graph on the labels. Indeed, for each circulation and each crossing $ij$, assign to $ij$ the sum of the two values on the incident segments of member $i$. Conservation gives the same value on member $j$. Summing along each member gives zero, since internal segments count twice and free ends carry zero. Conversely, start from zero at one end of each member and add the prescribed value at each meeting. The sum condition gives zero at the other end and conservation holds at every crossing. These maps respect inclusion of subfamilies, interpreting a deleted crossing on a surviving path as a subdivision.

Let $e_i$ denote the standard coordinate vectors and let $W$ be the sum-zero hyperplane in $\mathbb K^n$. Under $ij\mapsto e_i\wedge e_j$, the cycle space of the complete graph identifies with $\bigwedge^2 W$. Indeed the triangles through label $n$ map to the basis $(e_i-e_n)\wedge(e_j-e_n)$ for $i<j<n$. The same identification holds on every subset of labels, using its own sum-zero space.

Identify $\bigwedge^{2k}W$ with $\mathbb K$ and put
\[
 F(\alpha_1,\ldots,\alpha_k)=\alpha_1\wedge\cdots\wedge\alpha_k,
 \qquad \alpha_i\in\bigwedge^2 W.
\]
Every bivector has square zero in characteristic two, since each basis bivector squares to zero and cross terms occur twice. Thus $F$ is alternating. Pairing successive elements of a basis of $W$ gives a nonzero value. On any proper subfamily the corresponding sum-zero space has dimension less than $2k$, so the restriction vanishes.
\end{proof}

For $k=1$, three labels are necessary in every characteristic. Three segments with distinct pairwise crossings form a cycle while every two have acyclic union. Lemma~\ref{lem:gens} gives the matching upper bound.

\section{Application to prescribed thrackle drawings}
Choose a direction for each edge of a finite simple graph. Prescribe an order of the proper crossings along each edge, a sign at every crossing and a cyclic order at every original vertex. Require one crossing for each independent edge pair and no crossing for any incident pair. Each proper crossing has two occurrences, one on each participating edge. The prescribed signs specify alternating rotations at those crossings. A restriction deletes the unused edges from the lists and rotations.

\begin{corollary}
Such data are realizable on the oriented sphere if and only if every restriction to at most four edges is realizable with its inherited data. More generally, the corresponding sharp bound in orientable genus $g$ is $4g+4$.
\end{corollary}

\begin{proof}
Replace each crossing by a vertex. Each original edge becomes a path in the resulting graph with rotations. These paths meet pairwise, at either a crossing vertex or a common endpoint. The union of a subfamily is exactly the planarization of the restricted data up to the subdivision of edges at former crossings with deleted paths. Such subdivisions leave the genus unchanged. Isolated original vertices can be placed afterwards. A rotation-preserving embedding recovers the desired arcs by continuing through the opposite germs of each crossing vertex. Apply Theorem~\ref{thm:main} with $h=g+1$. The examples of Section 4 have underlying abstract graph a matching.
\end{proof}

The order of quantifiers matters here. All restrictions inherit one set of crossing signs and orders. Allowing each restriction to choose unrelated signs would require a separate argument. The result concerns the consistency of prescribed crossing patterns. It leaves open the edge bound in Conway's thrackle conjecture. For related necessary constraints on crossing patterns and their use in computation, see Filković~\cite{F}.

\section*{Formal verification and data availability}
 In the finite rotation model, Lean 4.36.0 verifies the equality of half the skew rank and the minimum genus over orientable completions, and the sharp $4g+4$ test. A separate proof in signed crossing words verifies the bundle construction for every genus and every restriction. The translation between these encodings and their interpretation as embeddings in topological surfaces remain outside Lean.

The companion archive (Zenodo, \href{https://doi.org/10.5281/zenodo.25671442}{\texttt{10.5281/zenodo.25671442}} for this version; version~1 is \href{https://doi.org/10.5281/zenodo.25254278}{\texttt{10.5281/zenodo.25254278}} and version~2 \href{https://doi.org/10.5281/zenodo.25484296}{\texttt{10.5281/zenodo.25484296}}) contains the Lean sources and kernel replay log, the six boundary calculations and the independent verification scripts. The mathematical proof uses no external solver.

\section*{Use of artificial intelligence}
At the author's direction, OpenAI Codex developed the proofs and the sharpness construction, wrote the verification programs and Lean formalisation, and drafted the manuscript. Independent human review is pending.

\end{document}